\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,65,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Designing a Log to Estimate the Value of the Best Policy},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\R}{\mathcal R}

\title{\vspace{-2.4em}Designing a Log to Estimate the Value\\ of the Best Policy}
\author{Ryan Saklad}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A trial designer can choose how often to sample each population and each action before outcomes arrive. The goal is one number, the mean outcome if each population received its best action. How should the designer allocate a fixed budget when populations have different numbers of actions? For population weight $q$ and menu size $k$ we allocate in proportion to $\min\{q,t(q^2 k\log(e k))^{1/3}\}$ and sample actions uniformly. A single balance equation gives $t$ from the budget. When the menus are sufficiently wide, the worst squared error is within a constant factor of the optimum over all i.i.d. logging laws and randomized estimates. The proof treats the weighted contributions of different populations simultaneously. We also give bounds for an existing log with arbitrary cell frequencies, including zeros, and identify the exact limiting error when some actions are never observed.
\end{abstract}

\section{How should a trial spend its budget?}

A service can test a few routing rules on routine requests and a much larger menu on specialized requests. Before investing in personalization, it may want to know the value of the best routing rule the system could ever attain with its available actions. How many observations should it spend on the specialized requests? Their share of traffic is only part of the answer. Even when the report is a single number, a large menu can make a rare population worth sampling heavily. With a smaller budget, estimating that row of the response table accurately may be too expensive to justify.

Let $x\in[d]=\{1,\ldots,d\}$ index contexts, called rows below. Context $x$ has $k_x\ge1$ actions and known target probability $q_x\ge0$, with $\sum_x q_x=1$. Each cell $(x,a)$ has an arbitrary outcome distribution on $[0,1]$ with mean $\theta_{xa}$. We want
\begin{equation}\label{eq:target}
 V=\max_{\pi}\sum_x q_x\theta_{x,\pi(x)}
   =\sum_x q_x\max_{a\in[k_x]}\theta_{xa}.
\end{equation}
The equality follows by choosing a maximizing action in each row. The task requires no recommendation of actions.

A fixed design is a probability vector $p=(p_{xa})$ over cells. For each of $n\ge1$ independent records $(X,A,Y)$, draw a cell from the same law $p$ and then an outcome from that cell's distribution. The design is known. A cell of zero probability still has a mean in~\eqref{eq:target}. A procedure $T$ reports a real number and may randomize conditionally on the log. Define
\[
 \R_n(p,q)=\inf_T\sup_{\text{outcome laws}}\E(T-V)^2,
 \qquad
 \R_n^*(q)=\inf_p\R_n(p,q).
\]
The menus are held fixed in both expressions. In the second problem the statistician may choose both the population sampled and the action probabilities before data collection. The sample counts are random. A trial with prescribed counts or one that reallocates after seeing outcomes is a different experiment.

\subsection{A design from one equation}

Use natural logarithms. Write
\[
 A_x=k_x(1+\log k_x),\qquad
 \ell_x=(q_x^2 A_x)^{1/3}.
\]
Choose the positive solution $t$ of the balance equation and define the logging population $m^*$ by
\begin{equation}\label{eq:balance}
 B=nt^3=\sum_x\min\{q_x,t\ell_x\},\qquad
 m_x^*=\frac{\min\{q_x,t\ell_x\}}{B}.
\end{equation}
Within a row sample actions uniformly, so $p^*_{xa}=m_x^*/k_x$. When no positive row is capped, $m_x^*$ is proportional to $q_x^{2/3} A_x^{1/3}$. A row with very small $q_x/A_x$ gets the capped amount $q_x/B$. The rule depends only on the target, menu sizes and budget.

For the lower bounds, choose integers $L_x\ge1$ satisfying
\begin{equation}\label{eq:levels}
 \sum_x e^{-L_x/4}\le 1/32 .
\end{equation}
One choice is $L_x=\lceil4\log(32d)\rceil$. Our sufficient width condition, for a common $0<\rho<1$, is
\begin{equation}\label{eq:width}
 k_x^{1-\rho}\ \ge\ 2{,}560{,}000\, L_x^3 \qquad (x\in[d]).
\end{equation}

\begin{theorem}[Choice of logging law]\label{thm:design}
The positive solution of~\eqref{eq:balance} exists and is unique. For every choice of menus,
\[
 \R_n^*(q)\le \R_n(p^*,q)\le36 B^2 .
\]
Under~\eqref{eq:levels}--\eqref{eq:width},
\[
 \R_n^*(q)\ \ge\ \frac{\rho}{400}\left(\frac{23}{27}B\right)^2 .
\]
The upper bound uses a deterministic estimate. The lower bound holds already for binary outcomes.
\end{theorem}

The large numerical constant in~\eqref{eq:width} comes from the proof. The assertion is useful as a rate statement. For example, take $L_x=\lceil4\log(32d)\rceil$ for every row. If $\min_{x\le d} k_x/(\log d)^{3+\eta}\to\infty$ as $d\to\infty$ for fixed $\eta>0$, then~\eqref{eq:width} holds eventually for any fixed $0<\rho<\eta/(3+\eta)$. We give no converse width threshold. For small menus our upper bound can be loose.

To see the allocation problem behind this theorem, let $m_x=\sum_a p_{xa}$. Write
\begin{equation}\label{eq:exposure}
 W(m)=\sum_x q_x\min\left\{1,\sqrt{\frac{A_x}{nm_x}}\right\},
\end{equation}
with the minimum equal to one at $m_x=0$. We will prove
\begin{equation}\label{eq:rowdesign}
 \frac{\rho}{400}W(m)^2\le \R_n(p,q),
 \qquad
 \R_n\big((m_x/k_x)_{xa},q\big)\le36 W(m)^2 .
\end{equation}
The left inequality assumes~\eqref{eq:levels}--\eqref{eq:width}. The right one holds for every menu. Thus a designer able to choose only the action probabilities can sample uniformly within each row and achieve the optimal order in this regime. The statistical point is that the contributions in~\eqref{eq:exposure} add \emph{before} squaring, even for a report of one number.

\begin{example}[The cost of proportional sampling]\label{ex:proportional}
For two rows take $k_1=h$, $k_2=h^3$, $q_2=1/h$, $q_1=1-1/h$ and $n=h^5$, with $h\to\infty$. Then $A_1\asymp h\log h$ and $A_2\asymp h^3\log h$. For large $h$ the minima in~\eqref{eq:exposure} use the square roots under both allocations below. Hence
\[
 W(q)^2\asymp \frac{h^2\log h}{n},
 \qquad W((1/2,1/2))^2\asymp\frac{h\log h}{n}.
\]
The first row alone forces $W(m)^2\gtrsim h\log h/n$ for any $m$. By~\eqref{eq:rowdesign}, the best design with proportional context sampling loses a factor of order $h$ in squared risk. Both displayed allocations can give positive probability to every action. Here and below $\asymp$ means two-sided bounds by fixed positive factors, and $\gtrsim$ denotes the lower direction.
\end{example}

\section{An exact allocation objective and a scalar rule}\label{sec:allocation}

Two-thirds powers in experimental allocation have important precedents. Hu, Zhu, Brunskill and Wager~\cite[Theorem 2.1 and Lemma 2.3]{hu} minimize a sum of inverse square roots for treatment choice in stratified Gaussian trials. Their weights include the cube root of a sum of variances. Shahverdikondori, Etesami and Kiyavash~\cite[Lemmas 3.1--3.3]{shah} obtain the population power $2/3$ for active context selection with a common number of arms, in a regime with many samples per population. They can adapt arm choices and measure the regret of the recommended actions. For the fixed log here the row cost is $A_x$, and the sampling radius saturates. The next result treats this saturation at any budget. It also permits target weights of zero.

\begin{theorem}[Allocating a finite budget]\label{thm:allocation}
For $S\subseteq[d]$ put $U_S=\sum_{x\in S}\ell_x$. Then
\begin{equation}\label{eq:subset}
 D:=\min_m W(m)
  =\min_{S\subseteq[d]}\left\{\sum_{x\notin S}q_x+\sqrt{U_S^3/n}\right\}.
\end{equation}
An optimizing subset with $U_S>0$ gives an optimal allocation by setting $m_x=\ell_x/U_S$ on $S$ and zero elsewhere. If $U_S=0$ for an optimizing set, $m=q$ suffices. For equal menu sizes, sorting by decreasing $q_x$ reduces the search to $d+1$ prefixes.
The scalar equation~\eqref{eq:balance} has exactly one positive root and
\begin{equation}\label{eq:ratio}
 \frac{23}{27}B\le D\le W(m^*)\le B .
\end{equation}
The ratio $W(m^*)/D$ can equal $27/23$.
\end{theorem}

\begin{proof}
For any allocation $m$, take $S$ to be its rows with $m_x>0$ and $\sqrt{A_x/(nm_x)}<1$. Put $y_x=q_x\sqrt{A_x/(nm_x)}$ on these rows. By H\"older's inequality,
\[
 U_S=\sum_{x\in S} y_x^{2/3}(nm_x)^{1/3}
 \le\left(\sum_{x\in S}y_x\right)^{2/3}n^{1/3}.
\]
The omitted rows contribute $\sum_{x\notin S}q_x$, proving the lower direction of~\eqref{eq:subset}. Conversely, for any $S$ with $U_S>0$ assign masses as stated. Each row in $S$ with $\ell_x>0$ then contributes at most $\ell_x\sqrt{U_S/n}$. The others in $S$ have zero target weight. When $U_S=0$ the candidate cost is one, an upper bound for every allocation. These observations prove the equality and attainment.

When all menu sizes agree, the row radius is the same decreasing function of the assigned mass in each row. For $q_i\ge q_j$ and $m_i<m_j$, swapping the masses changes the cost by $(q_i-q_j)$ times the difference between the smaller and the larger radius, a nonpositive number. Thus some optimal $m$ is decreasing in the given order. Its nonsaturated rows form a prefix. This proves the reduction.

To see existence in~\eqref{eq:balance}, note $\ell_x\ge q_x$. At $t=1/n$ the right side is at least $1/n$, and at $t=1$ it is one. The two sides are continuous, and after dividing by $t$ the left side is strictly increasing while the right side is nonincreasing. The unique root is in $[1/n,1]$ and $m^*$ is a probability vector. In a row with $0<t\ell_x<q_x$, substitution gives $q_x\sqrt{A_x/(nm_x^*)}=t\ell_x$. In all other rows the cap $q_x$ suffices. Thus $W(m^*)\le B$.

For the reverse comparison, in a row of positive mass set $u=t\ell_x$ and $y=q_x\sqrt{A_x/(nm_x)}$. The identity $u^3=nm_x t^3y^2$ and
\[
 4u^3-27uy^2+27y^3=(2u-3y)^2(u+3y)\ge0
\]
give $u\le y+(4/27)nm_x t^3$ for $y>0$. When $y=0$ both $u$ and $y$ vanish. Capping the first two terms at $q_x$ preserves the inequality. For a row of zero mass use $\min\{q_x,u\}\le q_x$. Summing over $x$ gives $B\le W(m)+(4/27)B$.

For equality take $n=9$, $k=(1,6)$ and $q=(8/13,5/13)$. At $t^3=1/13$ the two terms of the profile in~\eqref{eq:balance} are $4/13$ and $5/13$, since $A_2\ge6$. Hence $m^*=(4/9,5/9)$ and $W(m^*)=9/13$. Taking $m=(1,0)$ gives $8/39+5/13=23/39$, the lower endpoint of~\eqref{eq:ratio}.
\end{proof}

\begin{example}[Why menu sizes matter for the prefix search]\label{ex:prefix}
Let $n=4$, $q=(4/5,1/5)$ and $k=(2,1)$. Both $q_x$ and $q_x/A_x$ decrease strictly. Yet the unique optimizing subset in~\eqref{eq:subset} is $\{2\}$, of cost $9/10$. The empty set costs one. Since $\log 2>2/3$ we have $A_1>10/3$, so $\{1\}$ costs $1/5+(4/5)\sqrt{A_1/4}>9/10$. Also $\ell_1>5/4$ and $\ell_2>1/3$, so retaining both costs more than $\sqrt{(19/12)^3/4}>9/10$.
\end{example}

The constant $27/23$ concerns the deterministic objective $W$. The statistical inequalities~\eqref{eq:rowdesign} have different constants. Once those inequalities are proved, optimizing them gives
\begin{equation}\label{eq:subsetminimax}
 \rho D^2/400\le \R_n^*(q)\le36D^2
\end{equation}
under the width condition, with the upper bound again valid without it. Equation~\eqref{eq:ratio} then proves Theorem~\ref{thm:design}. A binary search in $[1/n,1]$ approximates the allocation in~\eqref{eq:balance} without subset enumeration.

\section{The statistical question and its antecedents}\label{sec:antecedents}

\paragraph{An optimal value versus a named policy.}
Off-policy evaluation asks for the performance of a particular rule~\cite{li,wang,ma}. Designing logs for that purpose is studied by Tucker and Joachims~\cite{tucker}, Mukherjee et al.~\cite{speed} and Douglas, Persson and Provost~\cite{douglas}. Saito and Joachims~\cite{saito} handle large action spaces via embeddings, and Zhan et al.~\cite{zhan} evaluate policies from adaptively logged contextual bandit data. Policy learning and empirical welfare maximization~\cite{swaminathan,kitagawa,athey} aim to output a low-regret decision rule. We seek the scalar value that a rule chosen with full knowledge of the response table could attain. The distinction between estimating the optimum and finding a policy is central in linear contextual bandits~\cite{kong,lee}. Meisami~\cite{meisami} studies its dependence on geometry when measurements can be chosen sequentially. Our lower bounds allow ties, a familiar source of nonregularity in inference for optimal values~\cite{luedtke,whitehouse}. Testing the benefit of a particular personalization procedure~\cite{personalize} involves a different comparison.

With one context, our target is the largest arm mean. Nguyen, Barrett and Jun~\cite{nguyen} analyze estimators given samples from each arm. Osogami, Honda and Komiyama~\cite[\S3, Theorems 1 and 6]{osogami} choose arms adaptively and stop at a random time. For Gaussian arms with a common variance, their expected sample size matches the instance-dependent lower bound to first order as the allowed failure probability tends to zero at fixed precision. Here we compare i.i.d. logging laws at a fixed sample size by the worst-case squared error for the weighted sum of row maxima.

\paragraph{The many-treatment problem.}
Two public research records from CausalSmith~\cite{joint,discrete}, the framework of Tan and Syrgkanis~\cite{system}, pose the original question about growing treatment menus and populations with many strata. One study~\cite{joint} develops moment-mixture likelihood kernels and identifies an OR approximation obstruction for a maximum using \v{S}palek~\cite{spalek}. A second~\cite{discrete} develops a hidden-winner lower bound, a separate moment construction on two contrasts and a split-sample upper bound. For equal populations with $K\ge2$ actions, the latter gives an upper bound of order $\min\{1,dK\log K/n\}$ and a matching lower bound when $d\le K^{1-\eta}$ for fixed $\eta>0$.

\paragraph{The uniform rate from a noisy-verification result.}
Gill, Kim, Bu and Bu~\cite[Theorem 1 and Appendix A]{gill} study the probability of at least one genuine success in a bank of attempts with noisy scores. Their theorem implies the uniform-log lower rate as $d,K\to\infty$ with $(\log d)^3=O(K^{1-\rho})$ for fixed $0<\rho<1$. This includes some sequences with $d$ growing faster than any power of $K$. We give the reduction in Appendix~\ref{app:gill}. The mechanism involves matching moments of an underlying success probability while separating the chance of at least one success. This problem is also closely related to noisy population recovery~\cite{psw,dos}.

That reduction uses a common menu, equal row weights and one known score channel shared by all rows. The channel can vary with the sample size and dimensions. The design problem optimizes over arbitrary probabilities, with possibly different menus and a target unrelated to those probabilities. The rowwise replacement method in~\cite{gill} suggests how to handle different experiments in different rows. We develop a fixed-sample bound with unequal cell probabilities that separates the testing budget from the weight of a row in the target. This distinction permits the lower bound for \emph{every} candidate design in~\eqref{eq:rowdesign}.

\paragraph{Scope of the large-menu assumption.}
In the binary-treatment models of~\cite{binary,overlap}, with unknown population frequencies and overlap bounded below by a positive constant, the squared risk has order $\min\{1,d/(n\log(ed))\}$. The upper bound carries over to the uniform submodel. The lower bound for a larger model need not do so. These results illustrate why a bound based on simultaneous estimation of actions need not be sharp for few actions.

\section{What can be learned from an existing log?}\label{sec:fixed}

Order the actions in each row by increasing \emph{joint} logging mass,
$p_{x1}\le\cdots\le p_{xk_x}$. For $z\ge0$ write
\[
 U(p,z)=
 \begin{cases}
  1,&p=0,\\
  \min\{1,\sqrt{z/(np)}\},&p>0.
 \end{cases}
\]
Define the upper and lower row radii
\begin{align}
 r_x&=\max_{1\le j\le k_x} U(p_{xj},1+\log j),\label{eq:upperrow}\\
 s_x&=\max_{1\le j\le k_x}
 \begin{cases}
  1,&p_{xj}=0,\\
  U\big(p_{xj},\log(1+j/(C L_x^3))\big),&p_{xj}>0,\ j\ge800L_x^2,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad C=1{,}280{,}000 .\label{eq:lowerrow}
\end{align}
A difficult row can have just one poorly sampled action or many. The rank $j$ counts a prefix of actions with masses at most $p_{xj}$. This gives a way to measure the difference.

\Needspace{13\baselineskip}
\begin{theorem}[Unequal logging probabilities]\label{thm:fixed}
For every logging law and levels satisfying~\eqref{eq:levels},
\begin{equation}\label{eq:profile}
 \frac1{100}\left(\sum_x q_xs_x\right)^2
 \le\R_n(p,q)\le
 \left(\sum_x q_x\min\{1/2,6r_x\}\right)^2 .
\end{equation}
Let $S$ be any set of rows such that, in each row of $S$ with $q_x>0$, some maximizing rank $j$ in~\eqref{eq:upperrow} satisfies
\[
 p_{xj}=0
 \quad\text{or}\quad j^{1-\rho}\ge C L_x^3
 \qquad (0<\rho<1).
\]
Then
\begin{equation}\label{eq:wide}
 \R_n(p,q)\ge\frac{\rho}{200}\left(\sum_{x\in S}q_xr_x\right)^2 .
\end{equation}
\end{theorem}

Thus the bounds agree up to constants if such rows account for a fixed positive share of $\sum_x q_x r_x$ and $\rho$ stays bounded away from zero. A large number of actions alone need not ensure this for a badly unbalanced log. A high rank in~\eqref{eq:lowerrow} supplies many places to hide a better action at once. The lower bound can vanish for a small menu with full support.

Xiao et al.~\cite[Theorem 1]{xiao} obtain the rank scale $\max_j\sqrt{\max\{1,\log j\}/n_j}$ for one-row simple regret with fixed counts $n_j$ in increasing order. Here the counts are random and the question is how the contributions of many rows combine for the scalar optimum. Maximal inequalities for heterogeneous Gaussian and sub-gamma variables~\cite[Lemmas 2.3--2.4]{handel}, \cite[Lemmas 9--10]{cohen} provide a related upper-bound principle. Sorting minimizes~\eqref{eq:upperrow} over assignments of ranks. Indeed among the first $j$ actions some action must receive rank at least $j$ under any assignment. Its mass is at most $p_{xj}$, so its radius is at least $U(p_{xj},1+\log j)$.

\begin{example}[Contributions at many scales]\label{ex:many}
Let $k_x=dx$, $q_x=1/d$, $Z=\sum_{i=1}^d i^3$ and $p_{xa}=x^2/(d Z)$ for all actions in context $x$. The logging context distribution is $x^3/Z$. Take $n=\lceil d Z(1+2\log d)\rceil$. A maximizing rank is $dx$ and $r_x\asymp1/x$ uniformly in $x$, since $\log d\le\log(dx)\le2\log d$. With common levels $\lceil4\log(32d)\rceil$ the condition in~\eqref{eq:wide} holds in every row for $\rho=1/2$ and large $d$. Consequently
\[
 \sqrt{\R_n(p,q)}\asymp\frac{\log d}{d}.
\]
Replacing all cell masses by the smallest one and all ranks by the largest gives a radius of constant order. At the other extreme, a lower bound that uses just one common perturbation size on a subset can lose a logarithm. If that size is at most $c r_x$ throughout a nonempty subset $S$, it is at most a constant times $1/\max S$, so its contribution after averaging is at most a constant times $1/d$.
\end{example}

\subsection{Unobserved actions}

For a set $E$ of cells, let $q[E]=\sum_xq_x\ind\{(x,a)\in E\text{ for some }a\}$ and $p(E)=\sum_{(x,a)\in E}p_{xa}$. Write $E_0$ for the cells of zero logging mass.
\begin{theorem}[The cost of missing a set]\label{thm:missing}
For any $E$,
\[
 \R_n(p,q)\ge \frac{q[E]^2}{4}\big(1-p(E)\big)^n.
\]
For fixed finite menus and fixed $p,q$, the risk tends to $q[E_0]^2/4$ as $n\to\infty$. If $q[E_0]=1$ the risk is exactly $1/4$ at every sample size.
\end{theorem}
\begin{proof}
This is the missing-set comparison of Li, Munos and Szepesv\'ari~\cite[Theorem 1]{li}, adapted to a maximum. Compare identically zero outcomes with deterministic outcomes $\ind\{(X,A)\in E\}$. The best values are zero and $q[E]$. On the event that the log misses $E$, the two experiments agree, including the conditional distribution of the report. For every report $v$ the average of $v^2$ and $(v-q[E])^2$ is at least $q[E]^2/4$. Integrating over this event gives the lower bound. Apply it with $E_0$. In~\eqref{eq:profile}, every fully observed row has $r_x\to0$ and every row touching $E_0$ has $r_x=1$. This proves the limit and the exact case.
\end{proof}

The width of a bounded-response identification interval can include the full unsupported mass for a named policy~\cite{manski,khan}. Here, in the least favorable response table, even one unsupported action can affect a row's entire target weight. This is a worst-case assertion. In a particular table an observed action may already have mean one.

\section{An estimate for arbitrary cell frequencies}\label{sec:upper}

For a positive cell mass use the score
\[
 Z_{xa}=\frac{1}{n p_{xa}}\sum_{i=1}^n
                \ind\{(X_i,A_i)=(x,a)\}Y_i.
\]
Use zero when the mass is zero. This is the with-replacement inverse-probability calculation of Hansen and Hurwitz~\cite{hh}, related to Horvitz--Thompson sampling~\cite{ht}. For a named policy under a change of target population, the context density ratio times the action weight in~\cite{uehara} gives the same score after weighting by $q_x$ and summing. The estimator here maximizes within each row. Write $\clip(v)=\min\{1,\max\{0,v\}\}$ and estimate the row maximum by
\[
 \widehat v_x=
 \begin{cases}
  \clip(\max_a Z_{xa}),&6r_x\le1/2,\\
  1/2,&6r_x>1/2 .
 \end{cases}
 \qquad \widehat V=\sum_x q_x\widehat v_x .
\]

\begin{proof}[Proof of the upper bounds in~\eqref{eq:profile} and~\eqref{eq:rowdesign}]
First bound the squared error of the clipped maximum in one row by $36r_x^2$ in expectation. Set $b=3r_x$ and suppress the row index. For $b\ge1$ the error bound is immediate. Otherwise every $p_j$ is positive and
\[
 n p_j b^2\ge9(1+\log j).
\]
Let $H_j=Z_j-\theta_j$. A single summand $Y\ind\{(X,A)=(x,j)\}$ in the numerator before scaling lies in $[0,1]$ and has second moment at most $p_j$. Using $e^u\le1+u+u^2$ for $|u|\le1$ and $1+u\le e^u$ shows that its centered exponential moment at $\lambda$ is at most $\exp(p_j\lambda^2)$ for $|\lambda|\le1$. Thus for $\gamma_j=n p_j b/2$, either sign satisfies
\[
 \E e^{\gamma_j(\pm H_j-b)}
 \le e^{-n p_j b^2/4}\le j^{-2}.
\]
The absolute error of the clipped maximum is at most $D_0=\max_j|H_j|$. Since
$D_0^2\le 2b^2+2(D_0-b)_+^2$ and $v_+^2\le2e^v$, using a maximizing coordinate and its sign gives
\[
 D_0^2\le 2b^2+\frac{b^2}{2}
             \sum_{j,\pm}e^{\gamma_j(\pm H_j-b)}.
\]
Indeed $\gamma_j b\ge9/2$, so $4/\gamma_j^2\le b^2/2$. The sum of $j^{-2}$ over positive integers is at most two by telescoping $2/(j(j+1))$. Hence the expected squared error is at most $4b^2=36r_x^2$. The midpoint option caps the root error at $1/2$. The triangle inequality in $L^2$ now gives the upper bound in~\eqref{eq:profile} without independence between rows. For uniform logging within each row, $r_x$ equals the corresponding radius in~\eqref{eq:exposure}, proving the second part of~\eqref{eq:rowdesign}.
\end{proof}

\section{Combining difficult rows in one scalar task}\label{sec:hybrid}

For the lower bounds take binary outcomes. In each row choose a set $S_x$ of good actions, with success probability $1/2+M_x$ for $a\in S_x$ and $1/2$ elsewhere, where $0\le M_x\le1/2$. The set is fixed across all observations. Put
\[
 H=\sum_x q_x M_x,\qquad
 V(\mathbf S)=\tfrac12+\sum_x q_x M_x\ind\{S_x\ne\varnothing\}.
\]
The values attainable by these tables lie in $[1/2,1/2+H]$.

Take two probability laws $P_x,Q_x$ on subsets of the actions in each row. With $u_x=P_x-Q_x$ set
\begin{align}
 g_x&=\sum_S u_x(S)\ind\{S\ne\varnothing\},\nonumber\\
 G_x&=\sum_{S,T}u_x(S)u_x(T)
       \left(1+\sum_{a\in S\cap T}4M_x^2 p_{xa}\right)^n . \label{eq:gram}
\end{align}
The two priors differ in how often a row has any good action. The quantity $G_x$ controls how well we can detect the change in that row in a log of exactly $n$ records.

\begin{lemma}[Changing one row at a time]\label{lem:hybrid}
If $G_x\le b_x^2$ for $b_x\ge0$, and a randomized report has mean squared error at most $C_0^2$ on every binary table, $C_0\ge0$, then
\[
 \sum_x q_x M_x g_x \le 2 C_0 + H\sum_x b_x .
\]
In particular, if $g_x\ge7/16$ and $\sum_x b_x\le1/32$, every report has worst squared error at least $H^2/25$.
\end{lemma}
\begin{proof}
Fix row $x$ and all the sets in other rows. Use as reference the table with a fair coin on row $x$. For a set $S$ on that row the one-record likelihood ratio is
\[
 1+2M_x(2Y-1)\ind\{X=x,\ A\in S\}.
\]
On all other rows the experiments agree, so this works even with deterministic outcomes there. The product of the ratios for $S,T$ has expectation $1+\sum_{a\in S\cap T}4M_x^2p_{xa}$. For the full log the likelihood ratios $L_S$ therefore satisfy
\[
 \E_{\rm ref}\left(\sum_S u_x(S)L_S\right)^2=G_x.
\]
Cauchy--Schwarz bounds the change in expectation of any statistic in $[0,H]$ by $Hb_x$. For a randomized statistic first condition on the data. Average over the other rows and change the independent row priors one at a time. Between $\bigotimes_x P_x$ and $\bigotimes_x Q_x$ the total change is at most $H\sum_x b_x$.

Project the report onto $[1/2,1/2+H]$ and subtract $1/2$. At each table the difference between its expectation and $V(\mathbf S)-1/2$ is at most $C_0$ by projection and Cauchy--Schwarz. The two prior means of the target differ by $\sum_x q_x M_x g_x$. Comparing them through the two expectations of the projected statistic proves the inequality. For $H>0$ the numerical assumptions force $C_0\ge(13/64)H>H/5$. For $H=0$ the lower bound is automatic.
\end{proof}

This argument compares prior averages of bias through a likelihood second moment, as in the work of Cai and Low~\cite[Theorem 2]{cailow}. The change-of-row strategy is closely related to~\cite[Appendix A.2]{gill}. Projection lets us use the mean gap directly, including when a few rows carry large target weights. No concentration assumption on the value of a random table is needed.

\section{How to hide the presence of a good action}\label{sec:priors}

Knowing the chance that each small set of actions is good can leave the chance that \emph{any} action is good uncertain. This is the approximate inclusion--exclusion problem~\cite{linial}. The duality for Boolean OR and AND has an extensive history~\cite{nisan,spalek,bun,bogdanov}, and Lee~\cite{tlee} gives a Lean formalization of discrete OR approximation. We use mixtures of independent inclusions with a latent rate, in the tradition of moment matching for discrete functionals~\cite{jiao,wu16,wu19} and the verifier argument~\cite{gill}. For clarity, we give the details for the constants needed here.

\begin{lemma}[Signed interpolation]\label{lem:weights}
For $L\ge1$ an integer, put $\alpha=1/(100L^2)$. There are finitely many $v_i\in[\alpha,1]$ and real $\xi_i$ such that
\[
 \sum_i\xi_i=\tfrac12,\qquad
 \sum_i\abs{\xi_i}\le1,\qquad
 \sum_i\xi_i v_i^j=0\quad(1\le j\le L).
\]
\end{lemma}
\begin{proof}
The affine map $v=(1+\alpha-(1-\alpha)z)/2$ sends $z_i=\cos(i\pi/L)$, $0\le i\le L$, to increasing points $v_i$ of the interval. The point $v=0$ corresponds to $y=(1+\alpha)/(1-\alpha)>1$. Take
\[
 2\xi_i=\prod_{j\ne i}\frac{y-z_j}{z_i-z_j}.
\]
Lagrange interpolation at $y$ gives the moment identities. The sign of $\xi_i$ is $(-1)^i$. Interpolating the Chebyshev polynomial $T_L$ with $T_L(z_i)=(-1)^i$ gives $2\sum_i\abs{\xi_i}=T_L(y)$. Write $y=\cosh u$ with $u>0$. Since $\cosh u\ge1+u^2/2$,
\[
 Lu\le 2L\sqrt{\alpha/(1-\alpha)}
 \le 2/\sqrt{99}<\log2.
\]
Thus $T_L(y)=\cosh(Lu)\le e^{Lu}<2$.
\end{proof}

Fix $j$ selected actions in a single row. They can be any subset of its menu. Use $P_\theta$ for the law that marks each of the $j$ independently with probability $\theta$ and leaves all others unmarked.

\begin{lemma}[Two priors]\label{lem:priors}
If $j\ge800 L^2$, put $v=400L^2/j$. There are priors $P,Q$ supported on subsets of the $j$ actions, with $u=P-Q$, satisfying
\[
 \sum_S u(S)\ind\{S\ne\varnothing\}\ge 7/16,
 \qquad
 2^L\left|\sum_{S\supseteq U} u(S)\right|\le (2v)^{|U|}
\]
for every $U$ in the selected menu.
\end{lemma}
\begin{proof}
For the points of Lemma~\ref{lem:weights}, set $\theta_i=vv_i$. Then $4/j\le\theta_i\le v\le1/2$. Use weights $(\abs{\xi_i}+\xi_i)/2$ and $(\abs{\xi_i}-\xi_i)/2$ on $P_{\theta_i}$ in the two mixtures. They sum to at most $3/4$ and $1/4$ respectively. Complete both to probability laws with $P_0$. Thus
\[
 u=\sum_i\xi_i P_{\theta_i}-\tfrac12 P_0.
\]
The gap for nonempty sets is $1/2-\sum_i\xi_i(1-\theta_i)^j\ge1/2-e^{-4}>7/16$. The signed inclusion mass vanishes for $U=\varnothing$. For $|U|=s>0$ it equals $\sum_i \xi_i\theta_i^s$, zero for $s\le L$ and at most $v^s$ in absolute value otherwise. Multiplying by $2^L$ proves the bound.
\end{proof}

\begin{lemma}[Unequal sampling frequencies]\label{lem:overlap}
For $u$ as in Lemma~\ref{lem:priors}, if $0\le c_a\le c$ on the selected actions, then
\[
 4^L\sum_{S,T}u(S)u(T)
 \left(1+\sum_{a\in S\cap T}c_a\right)^n
 \le \exp\!\left(j(2v)^2(e^{nc}-1)\right).
\]
\end{lemma}
\begin{proof}
For a signed mass $w$ and nonnegative weights $\mathbf c$ define
\[
 F_i(U,w,\mathbf c)=
 \sum_{S,T}w(S)w(T)\ind\{U\subseteq S\cap T\}
       \left(1+\sum_{a\in S\cap T}c_a\right)^i.
\]
At $i=0$ this is the square of the signed inclusion mass. Multiplying by one more factor gives
\[
 F_{i+1}(U,w,\mathbf c)
 = F_i(U,w,\mathbf c)+\sum_a c_a F_i(U\cup\{a\},w,\mathbf c).
\]
Repeated occurrences of an action simply repeat its indicator. The nonnegative coefficients give by induction both nonnegativity of every $F_i$ and
\[
 4^L F_i(U,u,\mathbf c)\le F_i(U,P_{2v},c\mathbf 1).
\]
The initial comparison follows by squaring the bound in Lemma~\ref{lem:priors}. The right side now has nonnegative summands, so we can bound the power by an exponential term by term. For two independent sets with law $P_{2v}$ the overlap has binomial law with parameters $j,(2v)^2$. Its exponential moment at $nc$ is $(1+(2v)^2(e^{nc}-1))^j$. This bounds $F_n(\varnothing,P_{2v},c\mathbf 1)$ and gives the claim.
\end{proof}

In particular, put $b=e^{-L/4}$. In a row with a selected $j$-action subset of masses at most $p_0$ and with improvement $M$, the priors have $G\le b^2$ provided
\begin{equation}\label{eq:feasible}
 j\ge800L^2,\qquad
 4n M^2 p_0\le \log(1+j/(C L^3)).
\end{equation}
Indeed use $c=4M^2p_0$. The exponent in Lemma~\ref{lem:overlap} is then at most $L/2$, and $4^{-L}e^{L/2}\le e^{-L/2}$. The power three comes from keeping the expected overlap of two sparse sets, of order $L^4/j$, within the exponential saving from matching $L$ moments.

\section{From the priors to the two risk bounds}\label{sec:conclusion}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:fixed}]
Choose a rank attaining $s_x$ and take $M_x=s_x/2$. If this is a positive radius at a positive cell mass, the first $j$ actions meet~\eqref{eq:feasible} with $p_0=p_{xj}$, by the definition of $U$. If the cell is absent, compare marking it alone to marking nothing. This gives gap one and $G_x=0$. With $M_x=0$ the same comparison on any action has zero cost. In every case we have $g_x\ge7/16$ and $G_x\le e^{-L_x/2}$. Apply Lemma~\ref{lem:hybrid} with $b_x=e^{-L_x/4}$ to obtain the lower bound in~\eqref{eq:profile}.

For~\eqref{eq:wide} a missing cell gives $r_x=s_x=1$. A maximizing rank satisfying $j^{1-\rho}\ge C L_x^3$ has $j\ge800L_x^2$ and $\log j\ge1$. Hence
\[
 \log(1+j/(C L_x^3))\ge \rho\log j\ge \tfrac{\rho}{2}(1+\log j).
\]
Taking square roots and clipping at one yields $s_x\ge\sqrt{\rho/2}\,r_x$. Restricting the sum to the qualifying rows proves the claim.
\end{proof}

\begin{proof}[Proof of the design lower bound in~\eqref{eq:rowdesign}]
For any candidate joint law, at least half of each row's actions have mass at most $2m_x/k_x$. Select $j\ge k_x/2$ such actions and set
\[
 M_x=\frac{\sqrt\rho}{4}
        \min\left\{1,\sqrt{\frac{A_x}{nm_x}}\right\}.
\]
By~\eqref{eq:width}, $j\ge800L_x^2$ and $j/(C L_x^3)\ge k_x^\rho$. For $m_x>0$,
\[
 4nM_x^2\frac{2m_x}{k_x}
 \le\frac{\rho}{2}(1+\log k_x)
 \le\rho\log k_x
 \le\log(1+j/(C L_x^3)).
\]
For a row of zero mass the left side is zero. Apply~\eqref{eq:feasible} and Lemma~\ref{lem:hybrid}. Since $H=(\sqrt\rho/4) W(m)$ we obtain $\R_n(p,q)\ge\rho W(m)^2/400$, as required.
\end{proof}

\section{Scope and verification}

The design guarantee concerns independent sampling under one law chosen before outcomes are observed. It makes no optimality claim for adaptive bandit sampling. It assumes known target weights and no structural relations between cells. In particular, estimating target frequencies, imposing smoothness across rows or restricting the policy class could change both the rate and the best design. The gap between~\eqref{eq:upperrow} and~\eqref{eq:lowerrow} remains for some designs, including small menus.

The accompanying Lean~4 development represents randomized estimates and conditional responses by Markov kernels. It proves the finite bounds on the risk for each design, the clipped rule and its sharp allocation ratio, the finite subset characterization, the equal-menu prefix rule and the optimized minimax bounds. It also proves the no-observation bound and the limiting risk for fixed menus. The squared loss is an extended nonnegative integral, so estimators of infinite risk are allowed. The checked statements use only the standard axioms of propositional extensionality, classical choice and quotient soundness. The examples with growing parameters and the literature reduction below are mathematical arguments in the text.

\paragraph{Research and writing.}
Ryan Saklad directed the research. The two CausalSmith research records~\cite{joint,discrete} supplied the original statistical question and important ideas, including the Boolean obstruction. Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted with the uniform-case derivations, signed-weight constructions, literature review, fixed-sample and design arguments, Lean proofs, and this manuscript under the author's direction.

\appendix
\section{Why the uniform case follows from noisy verification}\label{app:gill}

This comparison explains the role of Gill et al.~\cite[Theorem 1]{gill}. It is independent of the proofs above. Suppose $p_{xa}=1/(dK)$, $q_x=1/d$, $k_x=K$ and $d,K\to\infty$. Fix $0<\rho<1$ and suppose $(\log d)^3=O(K^{1-\rho})$. We show that their population result yields
\[
 \R_n(p,q)\gtrsim_\rho \min\{1,dK\log K/n\}.
\]

Use $d$ tasks, $K$ attempts on each and pass index $K$ in the no-audit experiment of~\cite{gill}. For each task independently draw a success rate $\theta$ from a common arbitrary distribution $F$ on $[0,1]$. The $K$ labels are conditionally independent Bernoulli variables of parameter $\theta$. A realized label table $z$ defines an admissible trial table with Bernoulli means $1/2+M z_{xa}$. Its normalized value $(V-1/2)/M$ is the fraction of tasks with any success. Its expectation equals the population endpoint
\[
 T_K(F)=1-\int (1-\theta)^K\,dF(\theta)
\]
and its mean absolute deviation is at most $1/(2\sqrt d)$, uniformly in $F$.

For one label $z$ use as its noisy score two independent Poisson counts of respective means $\lambda(1/2+Mz)$ and $\lambda(1/2-Mz)$. Use independent scores conditional on all labels. Write $Q_z$ for this known channel. Set
\[
 M^2=\min\{1/4,\rho dK\log K/(16n)\},
 \qquad \lambda M^2=\rho\log K/8.
\]
At $M=1/2$ the second count under $Q_1$ is identically zero. The total count has law $\operatorname{Pois}(\lambda dK)$ independent of the labels, with mean at least $2n$ and tending to infinity. Conditional on this count and the labels, the counts by cell and outcome are multinomial. Order the records uniformly at random. Whenever the total is at least $n$, the first $n$ are an exact log from that table. The shortfall probability is at most $\exp(-\lambda dK/8)$ by a Poisson tail bound.

For completeness, the Poisson likelihood formula gives
\[
 \chi^2(Q_1\Vert Q_0)=e^{4\lambda M^2}-1.
\]
For a single Poisson count with alternative mean $a$ and positive baseline mean $b$, the second moment of the likelihood is $\exp((a-b)^2/b)$ by summing the exponential series. The affinity is $\exp(-(\sqrt a-\sqrt b)^2/2)$ by the same calculation. Multiplying affinities here gives at most $e^{-\lambda M^2/4}$, since each squared difference of square roots is at least $\lambda M^2/4$. Thus the channels are separated in total variation by a positive constant for all sufficiently large $K$.

In the notation of equations (1)--(2) of~\cite{gill}, relabel their $d$ as $h=\min(K,\log d)$ and their threshold as $H_0$. For densities $f_i$ of $Q_i$ and $0<w\le1/2$,
\[
 D(w)=w^2\int\frac{(f_1-f_0)^2}{(1-w)f_0+w f_1}
 \le 2w^2(e^{4\lambda M^2}-1).
\]
Their $w$ solves $K D(w)=\eta h$ for a fixed $\eta>0$ set by channel separation, and $H_0=h^2/w$. It follows that
\[
 \frac{K}{H_0}=\frac{K w}{h^2}
 \ \ge\ \sqrt{\frac{\eta K}{2h^3(e^{4\lambda M^2}-1)}}
 \ \longrightarrow\ \infty ,
\]
because $e^{4\lambda M^2}=K^{\rho/2}$. We invoke Theorem~1 of~\cite{gill} for sequences of known channels with a common positive lower bound on the total variation distance between $Q_0$ and $Q_1$, including $M=1/2$. With this uniformity, the divergence of $K/H_0$ implies that the minimax expected absolute error for the population endpoint tends to $1/2$.

On the other hand, if a policy-value report has worst squared error $R$, the simulated log gives an endpoint estimate $\clip((T-1/2)/M)$ with expected absolute error at most
\[
 \sqrt{R}/M + 1/(2\sqrt d)+e^{-\lambda dK/8},
\]
using any value in $[0,1]$ on shortfall. Thus $R\ge(1/2-o(1))^2 M^2$. The comparison transfers a population result to realized tables via their prior mean. The finite design and rank bounds above use the fixed log directly.

\needspace{6\baselineskip}

\end{document}